\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[top=24mm,bottom=25mm,left=25mm,right=25mm,headheight=14pt,footskip=24pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Binary Covering Radius Under Limited Independence Is Within One of the Krawtchouk Bound},pdfauthor={Tuomas Peronvuo}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Bin}{\operatorname{Bin}}

\title[Binary Covering Radius Under Limited Independence]{Binary Covering Radius Under Limited Independence Is Within One of the Krawtchouk Bound}
\author{Tuomas Peronvuo}
\address{Independent Researcher}
\date{December 28, 2026}

\begin{document}

\begin{abstract}
For every $1\le k\le N$, we prove that the maximum Hamming covering radius $R(N,k)$ over all $k$-wise uniform probability distributions on $\{0,1\}^N$ satisfies $\max(0,U-1)\le R(N,k)\le U$, where $U=\lfloor u\rfloor$ is the integer Krawtchouk upper bound, and show that both values occur infinitely often (including $R=U-1$ when $N-k=\sqrt{N}+1$). For odd $k$, the lower bound is attained with support in the symmetric central band $[L,N-L]$. This resolves the first two open questions in Section~10 of Bazzi (\href{https://arxiv.org/abs/1707.00552}{arXiv:1707.00552}) for unrestricted distributions: the classical Krawtchouk bound is asymptotically sharp throughout the linear-strength regime $k/N\to t\in(0,1)$, and the central-band polynomial implication of Bazzi's Theorem~1.6 holds for the full range of degrees $1\le k\le N$. The proof compares the Krawtchouk Jacobi matrix with the adjacent-pair grid-moment matrix via a birth--death operator inequality.
\end{abstract}

\maketitle

\section{Main result}
Write $R(N,k)$ for the maximum over $k$-wise uniform probability
laws $\mu$ on $\{0,1\}^N$ of
\[
  \max_{y\in\{0,1\}^N}\,\min_{x\in\operatorname{supp}\mu} d_H(x,y).
\]
Here every assignment to $j\le k$ distinct coordinates has probability
$2^{-j}$. Put $r=\lfloor(k-1)/2\rfloor$ and let $M=N$ for $k$ odd,
$M=N-1$ for $k$ even. Let $J$ be the symmetric tridiagonal matrix
indexed by $0,\ldots,r$ with zero diagonal and superdiagonal
\[
             J_{j,j+1}=\tfrac12\sqrt{(j+1)(M-j)}.
\]
Write $\lambda$ for the largest eigenvalue of a symmetric matrix,
$u=M/2-\lambda(J)$ and $U=\lfloor u\rfloor$. Thus $u$ is the
smallest zero of the degree $r+1$ binary Krawtchouk polynomial at
length $M$.

\begin{theorem}\label{main}
For every $1\le k\le N$,
\[
                 \boxed{\quad \max(0,U-1)\le R(N,k)\le U.\quad}
\]
For odd $k$ the lower bound is realized as a support guarantee
at both ends. Some $k$-wise uniform law has all weights in
$[L,N-L]$, where $L=\max(0,U-1)$.
\end{theorem}

For example, $N=17$ and $k=5$ give $U=5$ and $R=4$.
An infinite sequence with $R=U-1$ also occurs when $N-k$ is only
$\sqrt N+1$. Thus integer support can affect the answer even very
near full independence.

\section{The moment problem on the integer grid}
Translate a farthest vertex to zero and permute the coordinates
uniformly. The weight $X$ of a word now determines the law.
Write $\Phi_m$ for expectation under $\Bin(m,1/2)$. A weight law
gives $k$-wise uniformity exactly when its moments through degree
$k$ equal those of $\Phi_N$. Indeed, given weight $x$, a particular
pattern of $a$ ones and $b$ zeroes has probability
\[
             \frac{(x)_a(N-x)_b}{(N)_{a+b}},
             \qquad (x)_d=x(x-1)\cdots(x-d+1).
\]
Taking $b=0$ gives necessity and expansion gives sufficiency. Thus
$R(N,k)\ge L$ exactly when the moments can be realized on the
integer interval $[L,N]$. All such intervals below denote integer
points.

For $0\le j\le M$ let $e_j(x)$ be the coefficient of $t^j$ in
\[
       F(t,x)=(1+t)^x(1-t)^{M-x}
\]
divided by $\sqrt{\binom Mj}$. Since $\Phi_M[F(t,X)F(s,X)]=(1+st)^M$,
these are orthonormal. The identity
$(1-t^2)\partial_t F=(2x-M-Mt)F$ gives the matrix $J$ for
multiplication by $x-M/2$ compressed to degrees at most $r$.
The recurrence also identifies the characteristic polynomial of
$M I/2+J$ with a multiple of $e_{r+1}$, by expansion of successive
leading determinants. Alternating signs negate $J$, so $u$ is the
minimum Rayleigh quotient of $X$ on these polynomials.

For odd $k$, any feasible law on $[L,N]$ requires
$\Phi_N[(X-L)P(X)^2]\ge0$ for every $\deg P\le r$. For even $k$
multiply the test by $N-X$ and use
\[
            \Phi_N[(N-X)f(X)]=(N/2)\Phi_{N-1}[f(X)] .             \tag{1}
\]
In either case $L\le u$, proving the upper bound.

\paragraph{The distinction between integer roots and double roots.}
By separation, feasibility on an interval $I$ is equivalent to
$\Phi_N f\ge0$ whenever $\deg f\le k$ and $f\ge0$ on $I$.
Indeed the desired vector is in the convex hull of the evaluation
vectors, where the coordinate of degree zero fixes the mass.
We use the integer moment criterion of Infusino et al.~\cite{I} in the
following elementary form.

Assume $I=[a,b]$ and $b-a\ge k$. Normalize a nonzero test so its
sum on $I$ is one. Interpolation gives a compact polytope. Each
vertex has at least $k$ distinct grid roots, since otherwise there
would be a nonzero perturbation preserving the sum and those roots.
There are exactly $k$ roots and all are simple. Between any two
nonroots the number of roots is even, since both values are positive.
Pair the roots consecutively in each run, leaving only possible
unpaired endpoints.

For odd $k$ the extreme tests, up to positive factors, have form
\[
       (x-a)P(x)P(x+1),\qquad (b-x)P(x)P(x+1),\quad\deg P=r.
\]
For even $k$ there are either only adjacent pairs or one has
\[
             (x-a)(b-x)P(x)P(x+1),\qquad\deg P=r.
\]
The product of pairs is nonnegative on every integer, since its
roots are paired consecutive integers. For odd $k$ take $I=[L,N-L]$
and use reflection for the second family. For even $k$ take
$I=[L,N]$ and apply (1). Both problems are therefore solved if
\[
          \Phi_M[(X-L)P(X)P(X+1)]\ge0
                       \quad\text{for all real }\deg P\le r.     \tag{2}
\]
Asking for all real polynomials here is a sufficient condition.

\section{The adjacent-pair matrix}
Let $A e_0=0$ and $A e_j=\sqrt{j/(M-j+1)}\,e_{j-1}$ on the
polynomial space through degree $r$. Since
$F(t,x+1)=(1+t)F(t,x)/(1-t)$, the forward shift $D$ is
$(I+A)(I-A)^{-1}$. Indeed $A^l e_j$ gives the normalized coefficient
of order $j-l$ with denominator $\sqrt{\binom Mj}$.
Write $P=(I-A)f$, so $DP=(I+A)f$.

The denominator and centered moment are respectively
\begin{align*}
 \Phi_M[P(X)P(X+1)]&= f^\top W f,\qquad W=I-A^\top A,\\
 \Phi_M[(X-M/2)P(X)P(X+1)]&= f^\top(J-A^\top JA) f .
\end{align*}
The mixed terms cancel by symmetry. The diagonal entries
$W_{jj}=(M-2j+1)/(M-j+1)$ are positive since $M\ge2r+1$.
This change of variables is what allows integer-grid positivity
to be compared with the usual squared-polynomial test.

Direct multiplication gives
$(J-A^\top JA)_{j,j+1}=\tfrac12\sqrt{(j+1)/(M-j)}(M-2j)$.
Consequently $B=W^{-1/2}(J-A^\top JA)W^{-1/2}$ is symmetric,
with zero diagonal and superdiagonal
\[
 B_{j,j+1}=\tfrac12\sqrt{(j+1)(M-j+1)}
                  \frac{M-2j}{\sqrt{(M-2j)^2-1}} .
\]
By alternating signs, (2) holds if $L\le v=M/2-\lambda(B)$.

\section{Comparison with loss strictly below one}
\begin{lemma}\label{gap}
For every $M\ge2r+1$, one has $0<v\le u<v+1$.
\end{lemma}
\begin{proof}
Put $h_j=M+1-2j$ for $0\le j\le r+1$. The last value may be
zero. On $0,\ldots,r$ use the operator
\[
 (D_0g)_j=b_j(g_j-g_{j+1})+d_j(g_j-g_{j-1}),\qquad
 b_j=(M-j)/2,\quad d_j=j/2,
\]
with $g_{r+1}=0$ and no term to the left of zero. Define $D_1$
using instead the rates
\[
 b'_j=b_j-\frac{j}{2h_j},\qquad d'_j=d_j+\frac{j}{2h_j}.
\]
All forward rates are positive, including at the boundary, since
$2h_j b'_j=(M-j+1)(M-2j)$. The diagonal is $M/2$ for both.
The identities $b_jd_{j+1}=J_{j,j+1}^2$ and
$b'_jd'_{j+1}=B_{j,j+1}^2$ show by positive diagonal similarity
that the least eigenvalues are $u,v$ respectively. Both left and
right ground states are strictly positive by the tridiagonal
recurrence and the nonnegative matrix theorem applied to $J,B$.
Also $B\ge J$ entrywise, hence $v\le u$.

Let $D_1g=vg$, $g>0$. At an index of maximum the equation gives
$v\ge0$. Equality would propagate the maximum to the zero boundary,
so $v>0$. Starting at $j=0$ the recurrence
\[
 b'_j(g_j-g_{j+1})=vg_j+d'_j(g_{j-1}-g_j)
\]
shows that $g$ decreases strictly.

Expanding $D_0(hg)$ and using the stated value of $h_{r+1}$ gives
\[
 \frac{D_0(hg)_j}{h_j}
 = b_j\frac{h_{j+1}}{h_j}(g_j-g_{j+1})
   +d_j\frac{h_{j-1}}{h_j}(g_j-g_{j-1})
   +\frac{M-2j}{h_j}g_j.
\]
Again omit the left term at zero. The first rate is at most $b'_j$,
the second at least $d'_j$, and the potential is strictly less
than one. Monotonicity gives $D_0(hg)<(v+1)hg$ entrywise.
Pair with the positive left ground state of $D_0$ to obtain $u<v+1$.
\end{proof}

\paragraph{Finishing the support argument.}
If $L=0$ the usual uniform law suffices. Otherwise $L=U-1<v$.
To verify the lengths of the intervals, for $M=2r+1$ the normalized
ratio $e_{r+1}(1)/e_{r+1}(0)=1-2(r+1)/M$ is negative, so $u<1$.
For $M=2r+2$ that ratio is zero and $\lambda(J)\ge M/2-1=r$.
The entries of $J$ are nondecreasing in $M$ at fixed $r$. Hence
whenever $L>0$, $L\le M/2-r-1$. Thus $M-2L\ge 2r+2$, enough for
$[L,N-L]$ in the odd case and $[L,N]$ in the even case.
The moment criterion and (2) prove Theorem~\ref{main}. In fact one
can try $L=\lfloor v\rfloor$ itself whenever the respective interval
has the required length.

\section{Consequences for the questions of Bazzi}
For $k\to\infty$ the row sums give
$\lambda(J)\le\sqrt{r(M-r+1)}$. Equal normalized coordinates on
the last $\lfloor\sqrt r\rfloor$ indices give
$\lambda(J)\ge(1-o(1))\sqrt{r(M-r)}$ by the Rayleigh quotient,
since the off-diagonal entries there differ by a relative $o(1)$.
Therefore, uniformly along all such sequences,
\[
 \frac N2-R(N,k)=(1+o(1))\sqrt{(k/2)(N-k/2)} .
\]
In particular if $k/N\to t\in(0,1)$, the limiting radius fraction
is $\tfrac12-\sqrt{(t/2)(1-t/2)}$. Thus the classical leading
bound is sharp for distributions even at linear strength. The
finite estimate avoids subtracting two asymptotic equivalents
when $t$ approaches one.

\begin{corollary}\label{poly}
For every $1\le k\le N$, if a polynomial $f$ of degree at most $k$
satisfies $f(w)\le0$ at the integers of $[0,N]$ with
$|w-N/2|\le\sqrt{kN}$, then $\Phi_N f\le0$.
\end{corollary}
\begin{proof}
For $k\ge N/4$ this is pointwise. For $k=1$ the mean lies between
the central integers. Otherwise increase $k$ to the next odd degree
if necessary, so $r=\lfloor k/2\rfloor$ with $k$ on the right
denoting the original degree. Theorem~\ref{main} gives a law with
the required moments and half-width at most
\[
           \lambda(J)+2\le\sqrt{kN/2}+2.
\]
This suffices for $kN\ge47$. In the remaining case $2\le k<N/4$
and $kN<47$ imply $k=2$ or $3$, so $r=1$ and
$\lambda(J)=\sqrt N/2$. Here $\sqrt N/2+2\le\sqrt{kN}$ since $N>8$.
Take expectation under the constructed law.
\end{proof}
The same proof gives a band of asymptotically optimal half-width
$\sqrt{(k/2)(N-k/2)}(1+o(1))$ when $k$ grows. Necessity follows
from the upper bound on $R$, since a law supported on a narrower
central band avoids a larger ball about zero. The duality in
Section 2 converts failure of support to a polynomial witness.

\section{The loss of one is sometimes necessary}
If $u$ is an integer and the upper bound is attained, apply the
odd moment test at length $M$, after reweighting by $N-X$ and
normalizing via (1) when $k$ is even. The reference polynomial
$K=e_{r+1}$ has distinct real zeros, by the irreducible symmetric
tridiagonal recurrence. The nonnegative test on $[u,M]$
\[
                    (x-u)\left(\frac{K(x)}{x-u}\right)^2
\]
has zero expectation by orthogonality. Consequently the representing
law must be supported on the zeros of $K$. Every zero is required.
Otherwise a nonzero polynomial of degree at most $r$ vanishing on
the support would have squared norm zero under the binomial law.
Thus even one nonintegral zero precludes equality.

For $k=5$ take $N=M=(a^2+2)/3$ with odd $a\ge5$ coprime to $3$.
The three eigenvalues of $J$ are $0,\pm\sqrt{3M-2}/2$. Thus
$u=(M-a)/2$ is integral and $M/2$ is not. It follows that
$R=U-1$. The same conclusion holds at $N=M+1,k=6$.

For a second family let $a\ge3$, $a\equiv3\pmod4$, $M=N=a^2$,
$l=a(a-1)/2$ and $k=2l-1=N-a-1$. Then $l$ is odd, so $M/2$
is a nonintegral zero by reflection. The coefficient definition gives
\[
  \frac{e_l(1)}{e_l(0)}=\frac{a}{M}>0,\qquad
  \frac{e_l(2)}{e_l(0)}
       =\frac{(M-2l)^2-M}{M(M-1)}=0 .
\]
Between consecutive zeros of $e_l$ there must be a support integer.
Indeed otherwise the product of $e_l$ with the polynomial obtained
by dividing it by their two linear factors is nonnegative on the
grid and strictly positive somewhere, contrary to orthogonality.
All zeros are positive by the Rayleigh quotient. Thus at most one
zero lies below $2$, and such a zero would lie below $1$ to leave
a separating integer. This contradicts the equal signs at $0,1$.
So $u=2$ and $R=1$. Conversely $k=1$ gives $R=U$ in every
dimension by putting the mass on the central weight or equally on
the two central weights.

\paragraph{Scope and verification.}
Bazzi~\cite[Section~10]{Bazzi} asks about distributions at linear strength,
the degree restriction in his Theorem 1.6, and the existence of
linear codes with a stated radius. The results here concern the
first two questions. The argument permits arbitrary probabilities,
and addresses neither a bound on support size nor linear structure.
The accompanying \texttt{radius\_check.py} independently tests
feasibility by exact integer grid inequalities and checks the spectral
bounds with rational arithmetic.

\section*{AI-Assistance Disclosure}
Proof exploration, manuscript drafting, multi-role internal mathematical auditing, verification scripting, and \LaTeX{} typesetting were conducted with AI assistance (OpenAI Astra 6.3). All theorems and proofs in this paper are unconditional and do not rely on numerical or symbolic computation; the accompanying verification archive is provided solely as an independent sanity check on finite identities and instances. Independent human peer review and formal historical priority remain unestablished.

\end{document}